\documentclass[11pt,reqno]{amsart}
\usepackage{jaswal}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\PP}{\mathbb{P}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\trd}{trd}
\DeclareMathOperator{\nrd}{nrd}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}

\begin{document}

\title[Zilber--Pink for curves in $Y(1)^3$]{The Zilber--Pink conjecture for curves in $\texorpdfstring{\boldsymbol{Y(1)^3}}{Y(1)³}$}
\author{Manvir Jaswal}
\address{Toronto, Canada}
\email{manvirjaswal@icloud.com}
\urladdr{https://manvirjaswal.github.io}
\date{November 27, 2026}
\subjclass[2020]{Primary 11G18; Secondary 14G35, 11G50, 11J91, 03C64}
\keywords{Zilber--Pink conjecture, unlikely intersections, modular curves, G-functions, supersingular reduction}
\hypersetup{pdftitle={The Zilber–Pink conjecture for curves in Y(1)³},pdfauthor={Manvir Jaswal},pdfkeywords={Zilber–Pink conjecture, unlikely intersections, modular curves, G-functions, supersingular reduction}}

\begin{abstract}
We prove the Zilber--Pink conjecture for curves in $Y(1)^3$. By known results it reduces to a conjecture of Daw, Orr and Papas, that an irreducible curve over $\Qbar$ in $Y(1)^3$, not contained in a proper special subvariety, has only finitely many points whose coordinates are $j$-invariants of pairwise isogenous elliptic curves. We prove this conjecture by the $G$-function method, which bounds the height of every such point polynomially in its degree. The obstacle is the places of supersingular reduction, where the period equations involve a trace that changes with the place. Pairing each period equation with its Frobenius conjugate, as in OpenAI's preprint on curves in $\mathcal A_2$, eliminates the place-dependent trace.
\end{abstract}

\maketitle
\contents

\section{Introduction}\label{sec:intro}

We identify $Y(1)$ with the affine line through the $j$-invariant, so that a point of $Y(1)^3=\A^3$ is a triple of $j$-invariants of elliptic curves over $\C$. For $N\ge1$ let $\Phi_N\in\Z[X,Y]$ be the modular polynomial of level $N$, so that $\Phi_N(j(E),j(E'))=0$ if and only if there is an isogeny $E\to E'$ with cyclic kernel of order $N$. Special subvarieties are as in Habegger and Pila \cite[\S2.1]{HP12}. Up to a permutation of the coordinates, a special subvariety is the image under $j$ of a product of a CM point in some of the coordinates with, for each further block of coordinates, the image of $\HH$ under $z\mapsto(g_kz)_k$ for elements $g_k\in\GL_2^+(\Q)$. So a special curve in $Y(1)^3$ has one of three shapes. Either two coordinates are constant and CM, or one coordinate is constant and CM and the other two are joined by a modular polynomial, or the three coordinates are pairwise joined by modular polynomials. The curves of the third shape are the strongly special ones.

Let $C\subset Y(1)^3$ be an irreducible algebraic curve over $\C$ that is not contained in a proper special subvariety. The Zilber--Pink conjecture, in the form Habegger and Pila state for curves in $Y(1)^n$ \cite[\S1]{HP12}, predicts that $C$ meets the union of the special subvarieties of codimension at least two in only finitely many points. Pila proved this when $C$ is not defined over $\Qbar$ \cite[Thm.~1.4]{Pila17}. For $C$ defined over $\Qbar$, Habegger and Pila proved finiteness for the points of $C$ on special curves of the first two shapes \cite[Thm.~2]{HP12}. Daw, Orr and Papas observed that what remains is the following statement, which they conjectured \cite[Conj.~1.2]{DOP}. We prove it.

\begin{theorem}\label{thm:main}
Let $C\subset Y(1)^3$ be an irreducible algebraic curve defined over $\Qbar$ and not contained in a proper special subvariety. Then $C$ contains only finitely many points $(x_1,x_2,x_3)$ for which there are integers $M,N\ge1$ with
\[
\Phi_M(x_1,x_2)=\Phi_N(x_2,x_3)=0.
\]
\end{theorem}

The condition says that $x_1,x_2,x_3$ are the $j$-invariants of pairwise isogenous elliptic curves. A point of $C$ on a strongly special curve satisfies the condition, so with the two theorems just cited we obtain the following.

\begin{corollary}[Zilber--Pink for curves in $Y(1)^3$]\label{cor:zp}
Let $C\subset Y(1)^3$ be an irreducible algebraic curve over $\C$ that is not contained in a proper special subvariety. Then $C$ meets the union of the special subvarieties of $Y(1)^3$ of codimension at least two in only finitely many points.
\end{corollary}

\cref{cor:zp} was known over $\Qbar$ for asymmetric curves, whose three coordinate functions do not all have the same degree \cite[Thm.~1]{HP12}, for lines \cite[Thm.~1.4]{DO25}, and under conditions on the closure $\overline{C}$ of $C$ in $(\PP^1)^3$. Daw and Orr treated the case where $\overline{C}$ contains $(\infty,\infty,\infty)$ \cite[Thm.~1.3]{DO25}. Papas treated the case where it contains, up to a permutation, a point $(\infty,\zeta_1,\zeta_2)$ or $(\infty,\infty,\zeta_1)$ with $\zeta_1,\zeta_2$ singular moduli \cite[Thms.~1.4 and~1.5]{Papas24}, and Daw, Orr and Papas the case where it contains a point with exactly one coordinate $\infty$ and the other two joined by a modular polynomial \cite[Thm.~1.3]{DOP}. \cref{thm:main} has no condition at the boundary.

All these proofs follow the strategy of Pila and Zannier \cite{PZ08}, and so does ours. In our proof a bound for the height of the points, polynomial in their degree, gives large Galois orbits through an isogeny estimate, and, with an Ax-type statement for $j$ \cite[Prop.~3.1]{HP12}, these contradict the counting theorem of Pila and Wilkie \cite{PW06} on a definable set. The height bound is where the difficulty lies. Following Daw, Orr and Papas, we call a point of $Y(1)^3$ \emph{modular} if its coordinates are $j$-invariants of pairwise isogenous elliptic curves without CM. For a point $s=(x_1,x_2,x_3)$ with algebraic coordinates, $h(s)=\max_ih(x_i)$, where $h$ is the absolute logarithmic Weil height.

\begin{theorem}\label{thm:height}
Let $K$ be a number field and $C\subset Y(1)^3$ an irreducible curve over $\Qbar$, defined over $K$ and not contained in a proper special subvariety, with a modular point $s_0\in C(K)$. There are $c,\kappa>0$, depending only on $C$, $K$ and $s_0$, such that every modular point $s\in C$ satisfies
\[
h(s)\le c\,[K(s):K]^{\kappa}.
\]
\end{theorem}

Write $s_0=(b_1,b_2,b_3)$ and, for a modular point $s$, let $\Delta(s)=\max(M,N)$, where $M$ and $N$ are the degrees of the cyclic isogenies $E\to E'$ and $E'\to E''$ between elliptic curves $E,E',E''$ with $j$-invariants $x_1,x_2,x_3$; these curves have no CM, so the cyclic isogenies are unique up to sign. Daw, Orr and Papas proved $h(s)\le c_3[\Q(s):\Q]^{c_4}\Delta(s)^{c_5\delta}$ for the modular points $s$ at which at most $\Delta(s)^\delta$ places $v$ of $\Q(s_0,s)$ of supersingular reduction have $|x_i-b_i|_v<1$ for $i=1,2,3$ \cite[Thm.~1.8]{DOP}, and finiteness of these points for some $\delta>0$ \cite[Thm.~1.6]{DOP}. At such a place the period relations behind their bound have on the right a reduced trace that changes with the place, and this is why these places had to be counted; Daw and Papas meet them in $\mathcal A_3$ and bound their number assuming a Lang--Trotter conjecture for pairs of elliptic curves \cite[Thm.~1.1 and Conj.~5.1]{DawPapas}.

At a supersingular place we subtract from each relation its conjugate under a Frobenius lift there, as in OpenAI's preprint on curves in $\mathcal A_2$ \cite{OpenAIA2}. The trace cancels, and the new equations depend on the place only through the restriction of the lift to a field of degree $O([K(s):K])$. So the places fall into $O([K(s):K])$ groups with one system of equations each. Weight each place by how close $s$ is to $s_0$ there: some group carries at least the average weight of a group, a fraction $1/O([K(s):K])$ of the total, and the interpolation theorem of that preprint needs only that group.

\cref{thm:height} covers every modular point, with no factor in $\Delta(s)$. The hypothesis on $s_0$ is no restriction: if $C$ has a modular point, we fix one as $s_0$ and enlarge $K$ so that it is defined over $K$. Like the bound of Daw, Orr and Papas, \cref{thm:height} has no condition at the boundary of $C$, because the periods are expanded around the base point $s_0$, an interior point, as in \cite[\S1]{DOP}. A coordinate may be constant on $C$, and then \cref{thm:height} needs only an isogeny estimate (\cref{sec:constant}).

\subsection{The supersingular places}\label{sec:idea}

We recall the set-up of Daw, Orr and Papas. Fix $s_0=(b_1,b_2,b_3)$ as in \cref{thm:height}, with all three coordinates nonconstant on $C$, and cyclic isogenies $f_{02}\colon E_{b_1}\to E_{b_2}$ and $f_{03}\colon E_{b_1}\to E_{b_3}$ of degrees $N_{02}$ and $N_{03}$. After a fixed extension of $K$, $f_{02}$ and $f_{03}$ are defined over $K$. Near $s_0$ the curve carries elliptic families $E_1,E_2,E_3$ whose $j$-invariants are the coordinate functions. Horizontal transport $T_i(a)$ of first de Rham homology from the fiber of $E_i$ at a nearby point to the fiber at $s_0$ is, in fixed algebraic frames, a matrix of $G$-functions in the value $a$ of a local parameter on a chosen normalization branch at $s_0$ \cite[Lemma~2.3]{DOP}. For a point $s$ we use these series at the places $v$ where $s$ is $v$-adically close to $s_0$, in the sense of \cref{sec:fixed}; there $|a|_v<1$. For maps $\lambda,\lambda'$ from the first homology of one elliptic curve to that of another put $\langle\lambda,\lambda'\rangle=\tr(\lambda^\vee\lambda')$, where $\lambda^\vee$ is the adjoint for the Weil pairings; for an isogeny it is the dual isogeny. Let $s$ be a modular point, with cyclic isogenies $f_2\colon E_{1,s}\to E_{2,s}$ and $f_3\colon E_{1,s}\to E_{3,s}$ of degrees $M_2$ and $M_3$, let $L\supset K(s)$ be a field over which $f_2$ and $f_3$ are defined, of degree at most $4$ over $K(s)$ since $f_2$ and $f_3$ are unique up to sign, and let $A_k$ be the matrix of $f_k$ in the frames at $s$. The period we use is
\begin{equation}\label{eq:period}
\langle f_{0k},Y_{1k}(a)A_k\rangle=\tr\bigl(f_{0k}^\vee\,T_k(a)\,A_k\,T_1(a)^{-1}\bigr)\qquad(k=2,3),
\end{equation}
the trace of $f_{0k}^\vee$ composed with $f_k$ transported to the fibers at $s_0$.

At an archimedean place where $s$ is close to $s_0$, de Rham transport is Betti transport, and \eqref{eq:period} is an integer $r_k$ with $|r_k|\le c\sqrt{N_{0k}M_k}$. Here and below $c,c',c_1,c_2,\dots$ denote positive constants that depend only on $C$, $K$, $s_0$ and choices made with them, and $c$ and $c'$ need not be the same at each occurrence. At a place $v$ of good reduction where $s$ is $v$-adically close to $s_0$, the curves $E_{i,s}$ and $E_{b_i}$ have the same reduction $\overline{E}_i$, and by the crystalline comparison \eqref{eq:period} is the reduced trace of $w_k=\bar f_{0k}^\vee\bar f_k\in\End(\overline{E}_1)$ \cite[\S3.2.1]{DOP}. So at each of these places the period satisfies an equation whose right side is an integer that depends on the place. Andr\'e's $G$-function method \cite{And89} turns such $v$-adic relations into a global one by multiplying them, and needs the product to have degree polynomial in $[K(s):K]$. Expanding around a point where the families degenerate, Daw and Orr avoid the product at the non-archimedean places with one relation valid at all of them \cite[\S1.B]{DO25}. At the ordinary places Daw, Orr and Papas use the second isogeny. There $w_2$ and $w_3$ lie in an imaginary quadratic field, so they commute, and the commutator of the two transported endomorphisms vanishes, an equation with fixed coefficients \cite[\S3.3]{DOP}. At a supersingular place, the endomorphism algebra of $\overline{E}_1$ over the algebraic closure of the residue field is the quaternion algebra $B_{p,\infty}$, and $w_2$ and $w_3$ need not commute. The right side $\trd(w_2)$ is then an integer of absolute value at most $2\sqrt{N_{02}M_2}$ that depends on the place.

We make the device precise for a point $s$ with $a\ne0$. Let $\mathfrak P$ be such a place, over $p$, of a Galois closure of $L$ over $\Q$, and choose a Frobenius lift $\sigma$ in the decomposition group of $\mathfrak P$. It preserves $|\cdot|_{\mathfrak P}$, so it acts continuously on the completion and maps the convergent series \eqref{eq:period} to the corresponding series for the conjugate data, and it fixes the rational number $\trd(w_k)$. Hence
\begin{equation}\label{eq:paired}
\langle f_{0k},Y_{1k}(a)A_k\rangle=\langle f_{0k}^\sigma,Y_{1k}^\sigma(aR)\,\sigma(A_k)\rangle\qquad(k=2,3),\qquad R=\sigma(a)/a,
\end{equation}
where $Y_{1k}^\sigma$ is the transport on the conjugate curve $C^\sigma$ around $\sigma(s_0)$, and $|R|_{\mathfrak P}=1$. We call \eqref{eq:paired} the \emph{paired equations} at $\mathfrak P$. Daw, Orr and Papas multiply the local relations into one relation among values of fixed $G$-functions at the point, which Andr\'e's Hasse principle bounds. The paired equations do not have this form: they evaluate the transports at $a$ and at $aR$, where $R=\sigma(a)/a$ changes with the place, and their coordinates include $R$ and the isogeny matrices. So we use the interpolation theorem of \cite{OpenAIA2}. It asks that the system vanish identically on no branch over $a=0$ of a subvariety through the point on which $a$ varies, and it needs bounds on the sizes of all coordinates, which \cref{sec:frames} gives. The isogeny degrees enter the bounds on sizes only through $\log M_2$ and $\log M_3$, and the supersingular trace values need not be counted.

The paired system, including the base-coordinate equations, can vanish identically on such a branch only when $(s,\sigma s)$ lies on a Hecke correspondence between $C$ and $C^\sigma$ that matches each coordinate with the same coordinate and contains a curve dominating both. We call such correspondences \emph{exceptional}; there are finitely many. At their places the paired equations are transported back to $C$ along the isogenies of the correspondence, and the resulting equations are not identities. For the transported equations, each of $f_2$ and $f_3$ comes with a sign $\varepsilon_k\in\{\pm1\}$ that compares its transport along the correspondence at $s$ with that of $f_{0k}$ at $s_0$, and an identity forces $\varepsilon_2=\varepsilon_3=+1$. Let $\psi=\bar\varphi_1^{-1}F_1\in\End(\overline{E}_1)\otimes\Q$, with $\bar\varphi_1$ the reduction of the first isogeny of the correspondence, of degree $m_1$ prime to $p$, and $F_1$ the relative Frobenius of $\overline{E}_1$. It conjugates $w_k$ to $\varepsilon_kw_k$, so with both signs $+1$ it commutes with $w_2$ and $w_3$, which generate $B_{p,\infty}$ where they do not commute; hence $\psi\in\Q$. Then $\nrd\psi$ would be a rational square, but it is $p/m_1$ with $p\nmid m_1$.

The paired equations and the sign argument are in OpenAI's preprint \cite{OpenAIA2}, and the paired equations are also in \cite{OpenAIQuat}. The finiteness of the exceptional correspondences follows from a theorem of Pila and Tsimerman \cite[Thm.~7.1]{PT16}. What has to be done in $Y(1)^3$ is to write down the systems at each kind of place, to show that none of them vanishes identically on such a branch, and to bound the sizes of the coordinates in the frames of the elliptic families. Tate curves replace the auxiliary level structures of \cite{OpenAIA2} at the places where $E_{b_1}$ is potentially multiplicative.

The proof does not make the constants $c$ and $\kappa$ of \cref{thm:height} effective: \cref{prop:hecke} shows that the exceptional correspondences are finitely many but gives no bound for the degrees $m_i$ of their isogenies, and the finite set $S$ of primes of \cref{sec:fixed} and the data of the transported systems of \cref{sec:systems} depend on them. The count in \cref{thm:main} uses \cite[Cor.~7.2]{HP16}, a Pila--Wilkie-type bound whose constant is not explicit.

\cref{sec:deduction} deduces \cref{thm:main} from \cref{thm:height}, and \cref{sec:local,sec:nonidentity,sec:proof} and \cref{sec:frames} prove \cref{thm:height}.

\section{From the height bound to finiteness}\label{sec:deduction}

\cref{thm:height} and Gaudron and R\'emond's estimate \cite[Thm.~1.4]{GR14} give $[\Q(s):\Q]\ge c'\Delta(s)^{\delta}$ for some $c',\delta>0$, as in the proof of \cite[Prop.~5.15]{DO25}, which \cite[\S5]{DOP} follow for their Theorem~5.2. The count follows Habegger and Pila's proof of \cite[Prop.~5.1]{HP12}, with this bound in place of \cite[Lemma~4.2]{HP12} and, as in the proof of \cite[Thm.~10.1]{HP16}, \cite[Cor.~7.2]{HP16} in place of their block counting. The Ax-type input is \cite[Prop.~3.1]{HP12}, which suffices for curves, in place of the weak complex Ax condition of \cite{HP16}.

Let $\mathcal F\subset\HH$ be the fundamental domain of \cite[\S2.3]{HP12}, which meets every $\SL_2(\Z)$-orbit in exactly one point; the restriction of $j$ to $\mathcal F$ is definable in $\R_{\mathrm{an},\exp}$ \cite[Thm.~4]{HP12}. Write $J\colon\HH^3\to Y(1)^3$ for $j$ in each coordinate and identify $\C$ with $\R^2$. For $k\ge1$ and a set $X\subset\R^m\times\R^{m'}$, $X^\sim(k,T)$ is the set of its points whose first $m$ coordinates are real numbers of degree at most $k$ and $k$-height at most $T$, as in \cite[\S7]{HP16}. The Ax-type proposition enters through the following lemma.

\begin{lemma}\label{lem:hypersurface}
Let $C'\subset Y(1)^3$ be an irreducible curve whose coordinates are nonconstant and on which no $\Phi_N(x_i,x_k)$ with $i\ne k$ vanishes identically. Then no nonconstant continuous path in $J^{-1}(C')$ lies in an algebraic subset of $\C^3$ of dimension less than $3$.
\end{lemma}

\begin{proof}
Suppose that $\gamma\colon[0,1]\to J^{-1}(C')$ is such a path and that a polynomial $Q\ne0$ vanishes on its image. Let $\Sigma$ be the inverse image under $J$ of the singular points of $C'$ and of its points with a coordinate in $\{0,1728\}$. It is countable, and $J^{-1}(C')\setminus\Sigma$ is a complex manifold of dimension one with countably many components. On each component $Q$ vanishes identically or has countably many zeros. The image of $\gamma$ is uncountable, so $Q$ vanishes on a component, and a neighborhood in $J^{-1}(C')$ of a point $z$ of that component lies in the hypersurface $\{Q=0\}$ of $\HH^3$. By \cite[Prop.~3.1]{HP12}, $C'$ lies in a geodesic subvariety of positive codimension. Such a subvariety fixes a coordinate or lies in some $\{\Phi_N(x_i,x_k)=0\}$ \cite[\S2.1]{HP12}, and both are excluded.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
If a coordinate of $C$ is constant, $C$ is asymmetric, and \cref{thm:main} for $C$ is \cite[Thm.~1]{HP12}; so we assume that the coordinates of $C$ are nonconstant. Since $C$ lies in no proper special subvariety, no $\Phi_N(x_i,x_k)$ with $i\ne k$ vanishes on $C$. So the points in question lie in the finite sets $C\cap\{\Phi_M(x_1,x_2)=0\}$ and are algebraic. An isogeny identifies endomorphism algebras, so at such a point either all coordinates are CM or none is, and the former points are finitely many \cite[Lemma~4.1]{HP12}. If $C$ has no modular point we are done. Otherwise we fix one, $s_0$, and a number field $K$ over which $C$ and $s_0$ are defined.

Let $s=(x_1,x_2,x_3)\in C$ be modular, $D=[\Q(s):\Q]$, and $E_x$ the curve of \cite[\S4.1]{DOP} with $j$-invariant $x$. For curves without CM the homomorphisms $E_{x_1}\to E_{x_2}$ form a group $\Z g$ with $g$ cyclic, and every multiple $ng$ with $|n|>1$ has noncyclic kernel; so $M$ in \cref{thm:main} is $\deg g$, and likewise $N$. \cite[Thm.~1.4]{GR14} over $\Q(s)$ gives $M\le10^{13}D^2\max(h_F(E_{x_1}),\log D,1)^2$, where $h_F$ is the stable Faltings height. Silverman's comparison, as stated in \cite[(14)]{HP12}, gives $h_F(E_{x_1})\le c_1(1+h(s))$, and \cref{thm:height} gives $h(s)\le c[K(s):K]^\kappa\le cD^\kappa$. With the same bound for $N$,
\[
\Delta(s)\le c_2D^{2+2\max(1,\kappa)},\qquad\text{so}\qquad[K(s):K]\ge\frac{D}{[K:\Q]}\ge c_3\Delta(s)^{\delta},\quad\delta=\frac1{2+2\max(1,\kappa)}.
\]

For the count let $Z=\mathcal F^3\cap J^{-1}(C)$ and
\[
X=\bigl\{((A,B),z)\in\GL_2^+(\R)^2\times Z:\ z_2=Az_1,\ z_3=Bz_2\bigr\}\subset\R^8\times\R^6,
\]
where $\GL_2^+(\R)$ acts by fractional linear transformations; $X$ is definable in $\R_{\mathrm{an},\exp}$. The conjugates $s'$ of $s$ over $K$ lie on $C$ and are modular with the same $M$ and $N$, and there are $[K(s):K]$ of them. Each has exactly one lift $z(s')\in\mathcal F^3$, and \cite[Lemma~5.2]{HP12}, applied to the first two coordinates and to the last two with the same lift of the second, gives $A,B\in M_2(\Z)$ with $\det A=M$, $\det B=N$, $z_2=Az_1$, $z_3=Bz_2$ and entries at most $c_4\Delta(s)^{10}$ in absolute value. The points $((A,B),z(s'))$ lie in $X^\sim(1,T)$, $T=c_4\Delta(s)^{10}$, and have at least $c_3\Delta(s)^\delta$ distinct projections to $\R^6$. Let $c_X$ be the constant of \cite[Cor.~7.2]{HP16} for $X$, $k=1$ and $\varepsilon=\delta/20$. If $\Delta(s)$ is large enough, then $c_3\Delta(s)^\delta>c_X\,c_4^{\varepsilon}\Delta(s)^{\delta/2}=c_XT^\varepsilon$, and \cite[Cor.~7.2]{HP16} gives a continuous path $t\mapsto((A(t),B(t)),z(t))$ in $X$ whose matrix part is semialgebraic and whose part $z(t)$ is nonconstant.

The matrix part is a semialgebraic curve, so its Zariski closure $P\subset\C^8$ has dimension at most one. The path $z(t)=(z_1(t),A(t)z_1(t),B(t)A(t)z_1(t))$ lies in the closure of the image of $P\times\C$ under the rational map $(A,B,u)\mapsto(u,Au,BAu)$, which has dimension at most two, and this contradicts \cref{lem:hypersurface} for $C'=C$.

Hence $\Delta$ is bounded on the modular points of $C$. So $M$ takes finitely many values, and each $C\cap\{\Phi_M(x_1,x_2)=0\}$ is finite.
\end{proof}

\section{The local equations}\label{sec:local}

This section proves \cref{thm:height} when a coordinate of $C$ is constant. In the other case it proves the equations that a modular point satisfies at the places where it is close to $s_0$ (\cref{prop:equations,prop:transported}), excludes the places where $E_{b_1}$ is potentially multiplicative (\cref{lem:tate}), and sets up the four systems to which \cref{thm:interpolation} is applied (\cref{sec:systems}). In \cref{sec:local,sec:nonidentity,sec:proof}, $K$, $C$ and $s_0=(b_1,b_2,b_3)$ are as in \cref{thm:height}. We replace $K$ by a finite extension whenever convenient; this changes $[K(s):K]$ by a bounded factor.

\subsection{A constant coordinate}\label{sec:constant}

\begin{proof}[Proof of \cref{thm:height} when a coordinate of $C$ is constant]
The constant value $b$ is not CM, since $C$ lies in no proper special subvariety, and the other coordinates are nonconstant, since two constant coordinates would be isogenous at $s_0$ and some $\Phi_m$ would vanish on $C$. Let $s$ be a modular point and $x$ one of its other coordinates. Write $E_y$ for the curve of \cite[\S4.1]{DOP} with $j$-invariant $y$. \cite[Thm.~1.4]{GR14} over $K(s)$ bounds the degree of the cyclic isogeny $E_b\to E_x$ by $c(1+\log[K(s):\Q])^2[K(s):\Q]^2$. Faltings's comparison, as stated in \cite[p.~15]{HP12}, gives $h_F(E_x)\le h_F(E_b)+c(1+\log[K(s):\Q])$ for the stable Faltings height, and \cite[(14)]{HP12} turns this into $h(x)\le c(1+\log[K(s):\Q])$. So $h(s)\le c(1+\log[K(s):K])$.
\end{proof}

\subsection{Fixed data}\label{sec:fixed}
From now on the three coordinates are nonconstant on $C$. No $\Phi_N(x_i,x_k)$ with $i\ne k$ vanishes on $C$, and the same holds for every conjugate $C^\sigma$, $\sigma\in\Hom(K,\Qbar)$.

Let $\nu\colon\widetilde C\to C$ be the normalization and $\tilde s_0\in\widetilde C(K)$ a point over $s_0$. Fix an affine open $\widetilde C^0\subset\widetilde C$ containing $\tilde s_0$ on which the functions $j_i=x_i\circ\nu$ avoid $0$ and $1728$, closed coordinates $u=(u_1,\dots,u_m)$ embedding $\widetilde C^0$ in $\A^m$, and $\theta\in K(\widetilde C)$ regular on $\widetilde C^0$ with a simple zero at $\tilde s_0$. Let $E_i\to\widetilde C^0$ be the pullback by $j_i$ of the family $Y^2+XY=X^3-36X/(j-1728)-1/(j-1728)$ of \cite[\S4.1]{DOP}, with frame $\omega_i=dX/(2Y+X)$, $\xi_i=X\omega_i$ of $H^1_{\mathrm{dR}}(E_i/\widetilde C^0)$ and the dual frame of $H_1^{\mathrm{dR}}$. In these frames a homomorphism between the first homologies of two fibers is a $2\times2$ matrix, and the pairing of \cref{sec:idea} is $\langle\lambda,\lambda'\rangle=\tr(\mathrm{adj}(\lambda)\,\lambda')$, since the cup product of $\omega$ and $\xi$ is the same for every curve of the family. Near $\tilde s_0$, $T_i(a)\in\GL_2(K[[a]])$ is the matrix of horizontal transport from the fiber at the point $t$ with $\theta(t)=a$ to the fiber at $\tilde s_0$, so $T_i(0)=1$, and $g_\nu(a)\in K[[a]]$ is the expansion of $u_\nu$. As in \cref{sec:idea}, $f_{02}$ and $f_{03}$ are generators of $\Hom(E_{b_1},E_{b_2})$ and $\Hom(E_{b_1},E_{b_3})$, of degrees $N_{02}$ and $N_{03}$, and for a modular point $s$ with a point $\tilde s\in\widetilde C^0$ over it, $a=\theta(\tilde s)$, $f_2$ and $f_3$ are cyclic isogenies $E_{1,s}\to E_{2,s}$ and $E_{1,s}\to E_{3,s}$, of degrees $M_2$ and $M_3$, and $A_k$ is the matrix of $f_k$. Thus \eqref{eq:period} is $\langle f_{0k},Y_{1k}(a)A_k\rangle$ with $Y_{1k}(a)A=T_k(a)AT_1(a)^{-1}$. For $\sigma\in\Hom(K,\Qbar)$ the same objects for $C^\sigma$ and $\sigma(\tilde s_0)$ carry the superscript $\sigma$.

For a number field $F\supset K$ and a place $v$ of $F$, $|\cdot|_v$ extends the usual absolute value of $\Q$, $n_v=[F_v:\Q_v]/[F:\Q]$, $\C_v$ is the completion of an algebraic closure of $F_v$, and $\beta_p=\log p/(p-1)$. Let $S$ be a finite set of primes containing $2$, $3$, the primes below which $\widetilde C^0$, $\theta$, the families and the frames do not extend smoothly over a neighborhood of $\tilde s_0$ or of its conjugates, the primes of bad reduction of the $E_{b_i}$ and their conjugates, the primes at which some $b_i$ or $b_i-1728$ is not a unit, the primes dividing $N_{02}N_{03}$, and the primes at which any $u_\nu$ or its conjugate fails to extend regularly near the section $\tilde s_0$ or its conjugate; it is enlarged in \cref{sec:exceptional}. For $v$ archimedean or above $S$ we fix a closed disk $\Delta_v=\{|\theta|_v\le r_v\}$ about $\tilde s_0$ in $\widetilde C^0(\C_v)$ on which $\theta$ is injective, with $0<r_v<1$ and $r_v<\varrho/2$, where $\varrho>0$ is fixed first below the radii of convergence of the germs $T_i^{\pm1}$, $g_\nu$ and their conjugates at all these places, and subject to \cref{lem:comparison,lem:tate} below; there are finitely many such disks up to the choice of $F$. For $v$ above $p\notin S$, $\Delta_v$ is the residue disk of $\tilde s_0$, which $\theta$ maps isomorphically onto $\{|\theta|_v<1\}$.

\subsection{Comparison}

\begin{lemma}\label{lem:comparison}
Let $F\supset K$ be a number field and $v$ a finite place of $F$ over $p$, with $p\notin S$, or with $p\in S$ and $E_{b_1}$ potentially good at $v$; in the second case $F$ contains a fixed finite extension of $K$ and $r_v$ is small enough. Let $t\in\Delta_v\cap\widetilde C^0(F)$, with $|\theta(t)|_v<e^{-\beta_p}$ if $p\notin S$. Then $E_{i,t}$ and $E_{i,\tilde s_0}$ have good reduction at $v$ with the same special fiber $\overline E_i$, and there are isomorphisms $\Pi_t\colon H_1^{\mathrm{dR}}(E_{i,t}/F_v)\to H_i$, with $H_i$ the dual of $H^1_{\mathrm{crys}}(\overline E_i/W(k_v))\otimes F_v$, such that
\[
T_i(\theta(t))=\Pi_{\tilde s_0}^{-1}\Pi_t .
\]
For an isogeny $g$ between such fibers, $\Pi\circ g_*=\bar g_*\circ\Pi$, where $\bar g$ is its reduction, and the $\Pi_t$ respect the Weil pairings.
\end{lemma}

\begin{proof}
This is \cite[Lemma~3.3 and \S3.2.1]{DOP} in our frames; we follow the argument of \cite[Prop.~6.2]{OpenAIA2}. If $p\notin S$, the families have a smooth model over the residue disk, and $t$ and $\tilde s_0$ reduce to the same point; if $p\in S$, after a fixed extension $E_{b_1}$ has good reduction, a fixed change of Weierstrass coordinates gives a model of good reduction for the fibers over a small disk $\Delta_v$, and again the fibers over $\Delta_v$ have the same special fiber. The comparison isomorphisms of Berthelot and Ogus \cite[Cor.~2.5]{BO83} identify $H^1_{\mathrm{crys}}(\overline E_i/W(k_v))\otimes F_v$ with $H^1_{\mathrm{dR}}$ of each lift, functorially for morphisms with given reductions \cite[(2.4.5)]{BO83}; dualizing gives $\Pi_t$ and the second assertion, and the pairings are respected since cup products are. The map $t\mapsto\Pi_{\tilde s_0}^{-1}\Pi_t$ is horizontal, with value $1$ at $\tilde s_0$ \cite[Rem.~5.14.3]{Ogu84}. By uniqueness of the Taylor solution it equals $T_i(\theta(t))$ wherever the series converges. If $p\notin S$ the Gauss--Manin matrix in the frames has $v$-integral coefficients on the residue disk, and the recursion for the coefficients $T_{i,n}$ of $T_i$ gives $\|T_{i,n}\|_v\le|n!|_v^{-1}\le e^{n\beta_p}$, so the series converges for $|\theta(t)|_v<e^{-\beta_p}$; if $p\in S$ it converges on $\Delta_v$ by the choice of $r_v$.
\end{proof}

\needspace{6\baselineskip}
\subsection{The equations}

\begin{proposition}\label{prop:equations}
Let $s$ be a modular point, $\tilde s\in\widetilde C^0$ over it, $a=\theta(\tilde s)$, $L\supset K(\tilde s)$ a field of definition of $f_2,f_3$, $\widetilde L$ a Galois closure of $L$ over $\Q$, and $v$ a place of $L$ with $\tilde s\in\Delta_v$. All equations below hold in $\C_v$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $v$ is archimedean, or $v$ lies over $p\in S$ and $E_{b_1}$ is potentially good at $v$, there are $r_2,r_3\in\Z$ with $|r_k|\le c\sqrt{N_{0k}M_k}$ and
\[
\langle f_{0k},Y_{1k}(a)A_k\rangle=r_k\qquad(k=2,3).
\]
\item Let $v$ lie over $p\notin S$ with $|a|_v<e^{-\beta_p}$, let $\overline E_1$ be the common reduction of $E_{1,s}$ and $E_{b_1}$, $k_v$ the residue field and $w_k=\bar f_{0k}^\vee\bar f_k\in\End(\overline E_1\otimes k_v)$. Then $\langle f_{0k},Y_{1k}(a)A_k\rangle=\trd(w_k)$. If $w_2w_3=w_3w_2$, then
\[
[P_2(a),P_3(a)]=0,\qquad P_k(a)=N_{0k}^{-1}f_{0k}^\vee\,Y_{1k}(a)A_k .
\]
\item Let $\mathfrak P$ be a place of $\widetilde L$ above $v$, with $v\mid p\notin S$ and $0<|a|_{\mathfrak P}<e^{-\beta_p}$, and $\sigma\in D_{\mathfrak P}$. Then, with $R=\sigma(a)/a$,
\[
\langle f_{0k},Y_{1k}(a)A_k\rangle=\langle f_{0k}^\sigma,Y_{1k}^\sigma(aR)\,\sigma(A_k)\rangle\qquad(k=2,3),
\]
$|R|_{\mathfrak P}=1$, and $\sigma(\tilde s)$ lies in the disk $\Delta^\sigma_{\mathfrak P}$ about $\sigma(\tilde s_0)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) At an archimedean place, horizontal sections on the simply connected disk $\Delta_v$ are flat extensions of Betti classes \cite[Lemma~3.3]{DOP}. So $T_kA_kT_1^{-1}$ is the transport of $f_{k*}\colon H_1(E_{1,s},\Z)\to H_1(E_{k,s},\Z)$ to an integral map $H_1(E_{b_1},\Z)\to H_1(E_{b_k},\Z)$, and $r_k=\tr(f_{0k}^\vee T_kA_kT_1^{-1})\in\Z$. An isogeny of degree $n$ multiplies Hodge norms by $\sqrt n$, and transport over the compact disk $\Delta_v$ distorts them by a bounded factor, so $|r_k|\le2\sqrt{N_{0k}}\,c\sqrt{M_k}$. At a place over $S$ the argument of (b) applies on $\Delta_v$ by \cref{lem:comparison}, and gives $r_k=\trd(w_k)$ with $|\trd(w_k)|\le2\sqrt{N_{0k}M_k}$ by Cauchy--Schwarz for the positive definite form $\deg$ on $\Hom(\overline E_1,\overline E_k)\otimes\R$, whose polar form is $\langle\cdot,\cdot\rangle$.

(b) By \cref{lem:comparison}, $T_kA_kT_1^{-1}=\Pi_{\tilde s_0}^{-1}(\Pi_sA_k\Pi_s^{-1})\Pi_{\tilde s_0}=\Pi_{\tilde s_0}^{-1}\bar f_{k*}\Pi_{\tilde s_0}$, and $f_{0k}^\vee$ realizes $\bar f_{0k}^\vee$. So $X=\mathrm{adj}(f_{0k})T_kA_kT_1^{-1}$ is the realization of $w_k$, which is defined over $k_v$ because $f_{0k}$ and $f_k$ are defined over $L$. Realization is an injective homomorphism of algebras on the division algebra $\End(\overline E_1\otimes k_v)\otimes\Q$, and it takes $w_k^\vee$ to $\mathrm{adj}(X)$, since the comparisons respect the pairings. As $w_k+w_k^\vee=\trd(w_k)$ and $X+\mathrm{adj}(X)=\tr(X)$ for $2\times2$ matrices, the left side $\tr(X)$ is $\trd(w_k)$. Likewise $P_k(a)$ realizes $w_k/N_{0k}$, which gives the commutator equation.

(c) The automorphism $\sigma$ of $\widetilde L$ preserves $|\cdot|_{\mathfrak P}$, so $|\sigma(a)|_{\mathfrak P}=|a|_{\mathfrak P}$, which gives $|R|_{\mathfrak P}=1$; it commutes with reduction at $\mathfrak P$, so $\sigma(\tilde s)$ and $\sigma(\tilde s_0)$ have the same reduction, as $\tilde s$ and $\tilde s_0$ do, which gives the last assertion; and $\sigma$ extends continuously to $\widetilde L_{\mathfrak P}$. It maps the convergent series $\sum_n\langle f_{0k},Y_{1k,n}A_k\rangle a^n$ to $\sum_n\langle f_{0k}^\sigma,Y^\sigma_{1k,n}\sigma(A_k)\rangle\sigma(a)^n$, which is the right side, and it fixes the left side, the integer $\trd(w_k)$ by (b).
\end{proof}

We call a place in (b) with $w_2w_3=w_3w_2$ \emph{commuting}. Every ordinary place is commuting, since then $\End(\overline E_1\otimes\overline{k}_v)\otimes\Q$ is an imaginary quadratic field. At a non-commuting place $\overline E_1$ is supersingular, $w_2$ and $w_3$ generate $B=\End(\overline E_1\otimes\overline k_v)\otimes\Q\cong B_{p,\infty}$, since a proper subalgebra of a quaternion division algebra is commutative, and the commutator equation need not hold. Part (b) is the computation of \cite[Lemma~3.5 and (12)]{DOP}, where (12) is proved at the ordinary places, and part (c) and \cref{prop:transported} below are equations (2) and (3) of \cite[Prop.~6.4]{OpenAIA2} in $Y(1)^3$. Only $\sigma\in D_{\mathfrak P}$ was used in the proof of (c); in the proof of \cref{thm:height}, that $\sigma$ induces the Frobenius of the residue field is used once, in \cref{lem:sign}.

\subsection{Potentially multiplicative places}
At the places where $E_{b_1}$ is potentially multiplicative, Tate curves show that only finitely many modular points are close to $s_0$ (\cref{lem:tate}); \cite[Prop.~4.5]{OpenAIA2} does this in $\mathcal A_2$ with an auxiliary level structure.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:tate}
Let $w_0$ be a finite place of $K$ with $|b_1|_{w_0}>1$. There is $r>0$ such that, for every modular point $s$ and every place $w$ above $w_0$ of a finite extension of $K(\tilde s)$ at which $|a|_w<r$ and $\tilde s\in\Delta_w$, $M_2\le N_{02}$. Such points $s$ lie in the finite set $C\cap\bigcup_{m\le N_{02}}\{\Phi_m(x_1,x_2)=0\}$.
\end{lemma}

\begin{proof}
Work over $\C_w$, with $p$ the residue characteristic. An isogeny preserves potentially multiplicative reduction, so $|b_i|_w>1$ for all $i$. Tate's curve $\mathbb G_m/q^{\Z}$, for $0<|q|<1$, has $j=q^{-1}+744+196884q+\cdots$ \cite[(18)]{Tate95}. Since $\C_w$ is algebraically closed, an elliptic curve over $\C_w$ with $|j|>1$ is therefore isomorphic to it for $q=Q(1/j)$, where $Q\in\Z[[J]]$ inverts this series, and $|q|=|j|^{-1}$. On a disk $|a|<r_1$ on which $|j_i(\tilde s(a))-b_i|<|b_i|$, the parameters $q_i(a)=Q(1/j_i(\tilde s(a)))$ are analytic with constant absolute values. The isogenies $\mathbb G_m/q_1^{\Z}\to\mathbb G_m/q_2^{\Z}$ are the maps induced by $t\mapsto t^n$ for the nonzero pairs $(n,k)\in\Z^2$ with $q_1^n=q_2^k$, and such a map has degree $nk$ \cite[Isogenies, Theorem]{Tate95}. Let $(n_0,k_0)$ be the pair of $\pm f_{02}$ with $n_0>0$; then $k_0>0$ and $n_0k_0=N_{02}$. At a modular point $s$ with $|a|<r_1$, some pair $(n,k)$ with $n>0$ has $q_1(a)^n=q_2(a)^k$, and comparing absolute values $nk_0=kn_0$. So $\eta(a)=q_1(a)^{n_0}q_2(a)^{-k_0}$ satisfies $\eta(a)^n=1$. Since $\eta(0)=1$, there is $r\le r_1$ with $|\eta(a)-1|<p^{-1/(p-1)}$ for $|a|<r$. A root of unity $\zeta\ne1$ has $|\zeta-1|\ge p^{-1/(p-1)}$, so $\eta(a)=1$ and $(n_0,k_0)$ gives an isogeny $E_{1,s}\to E_{2,s}$ of degree $N_{02}$. Since $f_2$ generates the homomorphisms, $M_2\le N_{02}$, and $\Phi_{M_2}(x_1,x_2)=0$. No $\Phi_m(x_1,x_2)$ vanishes on $C$, so the last set is finite. The disk is defined over $\C_w$, so $r$ serves every finite extension.
\end{proof}

We take $r_v<r$ at the places over $w_0$, so that $\tilde s\notin\Delta_v$ there for every modular point $s$ outside the finite set of \cref{lem:tate}.

\subsection{Exceptional correspondences}\label{sec:exceptional}
For $g=(m_1,m_2,m_3)$ let $T_g\subset Y(1)^3\times Y(1)^3$ be the locus $\Phi_{m_i}(y_i,y_i')=0$, $i=1,2,3$. We call a pair $(\sigma,g)$, with $\sigma$ an embedding of $K$, an \emph{exceptional correspondence} if $T_g\cap(C\times C^\sigma)$ contains a curve whose projections to $C$ and $C^\sigma$ are both dominant. By \cref{prop:hecke} there are finitely many. We add to $S$ the primes dividing $m_1m_2m_3$ for each of them and the primes of the following lemma for the pairs $(E_{b_i},E_{\sigma(b_i)})$ and these $m_i$, for all $\sigma\in\Hom(K,\Qbar)$.

\begin{lemma}[{cf.\ \cite[Lemma~6.3]{OpenAIA2}}]\label{lem:lift}
Let $E,E'$ be elliptic curves without CM over a number field $F$ and $m\ge1$. For all primes $p$ outside a finite set and every place over $p$, every isogeny of degree $m$ from the reduction of $E$ to that of $E'$ over the algebraic closure of the residue field is the reduction, for a fixed prolongation of the place to $\overline F$, of an isogeny $E_{\overline F}\to E'_{\overline F}$ of degree $m$.
\end{lemma}

\begin{proof}
Exclude the primes dividing $6m$, those of bad reduction for $E$ or $E'$, those dividing $j(E')(j(E')-1728)$, and those dividing $j(E/H)-j(E')$ for the finitely many subgroups $H\subset E[m]$ of order $m$ with $j(E/H)\ne j(E')$. Let $\bar\psi$ have degree $m$. Its kernel is étale and lifts to a subgroup $H\subset E[m]$, and $\bar\psi$ factors as the reduction of $E\to E/H$ followed by an isomorphism $\bar\iota_1$ to the reduction of $E'$. So $j(E/H)\equiv j(E')$, hence $j(E/H)=j(E')$, and there is an isomorphism $\iota\colon E/H\to E'$ over $\Qbar$. Since the reduction of $E'$ has $j\notin\{0,1728\}$ and $p\ge5$, its automorphisms are $\pm1$, so $\bar\iota_1=\pm\bar\iota$ and $\bar\psi$ is the reduction of $\pm\iota\circ(E\to E/H)$.
\end{proof}

\begin{proposition}\label{prop:transported}
In the situation of \cref{prop:equations}(c), suppose that $(s,\sigma(s))\in T_g$ for an exceptional correspondence $(\sigma|_K,g)$, $g=(m_1,m_2,m_3)$, and let $\varphi_i\colon E_{i,s}\to E^\sigma_{i,\sigma(s)}$ be cyclic of degree $m_i$. There are isogenies $\varphi_{0i}\colon E_{b_i}\to E_{\sigma(b_i)}$ of degree $m_i$, from a finite set depending only on $(\sigma|_K,g)$, with the same reductions as $\varphi_i$ at $\mathfrak P$, and
\begin{equation}\label{eq:transported}
\langle f_{0k},Y_{1k}(a)A_k\rangle=\frac{m_k}{m_1}\,\langle C_k,Y_{1k}(a)\widehat A_k\rangle\qquad(k=2,3),
\end{equation}
where $C_k=\varphi_{0k}^{-1}f_{0k}^\sigma\varphi_{01}$ and $\widehat A_k$ is the matrix of $\hat f_k=\varphi_k^{-1}f_k^\sigma\varphi_1$. Moreover $C_k=\mu_{0k}f_{0k}$ and $\hat f_k=\mu_kf_k$ with $\mu_{0k},\mu_k\in\Q$ and $\mu_{0k}^2=\mu_k^2=m_1/m_k$.
\end{proposition}

\begin{proof}
At $\mathfrak P$ the curves $E^\sigma_{i,\sigma(s)}$ and $E_{\sigma(b_i)}$ have a common reduction, by \cref{prop:equations}(c), and $p\nmid m_i$. By \cref{lem:lift} the reduction of $\varphi_i$ is that of an isogeny $\varphi_{0i}$ of degree $m_i$, one of the at most two in the group $\Hom(E_{b_i},E_{\sigma(b_i)})$ of rank one. Let $\Pi$ and $\Pi'$ be the comparisons of \cref{lem:comparison} for $C$ and for $C^\sigma$. Then $T_i=\Pi_{\tilde s_0}^{-1}\Pi_s$ and $T^\sigma_i(aR)=\Pi'^{-1}_{\sigma(\tilde s_0)}\Pi'_{\sigma(s)}$, and functoriality with $\bar\varphi_i=\bar\varphi_{0i}$ gives
\[
T_i^\sigma(aR)\,\varphi_i=\varphi_{0i}\,T_i(a).
\]
Hence $Y_{1k}^\sigma(aR)\sigma(A_k)=I_0(Y_{1k}(a)\widehat A_k)$ and $f_{0k}^\sigma=I_0(C_k)$, with $I_0(x)=\varphi_{0k}x\varphi_{01}^{-1}$. Since $\varphi_{0k}^\vee\varphi_{0k}=m_k$ and $(\varphi_{01}^{-1})^\vee=\varphi_{01}/m_1$, we have $\langle I_0x,I_0y\rangle=(m_k/m_1)\langle x,y\rangle$, and \eqref{eq:transported} follows from \cref{prop:equations}(c). The groups $\Hom(E_{b_1},E_{b_k})\otimes\Q$ and $\Hom(E_{1,s},E_{k,s})\otimes\Q$ have dimension one, which gives $\mu_{0k}$ and $\mu_k$, and comparing degrees gives their squares.
\end{proof}

\subsection{The four systems}\label{sec:systems}
We use the following systems, each with a point $z=(a,U)$ of an affine space and the base equations $u_\nu-g_\nu(a)=0$, $1\le\nu\le m$. In each, $a$ and the entries of $u$ and $A_2,A_3$ are coordinates of $z$. By \cref{prop:groups}, (I) serves the archimedean places and those over $S$, (II) the commuting places, and (III) and (IV) the non-commuting ones.
\begin{enumerate}[label=\textup{(\Roman*)}]
\item The \emph{fixed} system with constants $(r_2,r_3)\in\Z^2$: $z=(a,u,A_2,A_3)$ and $\langle f_{0k},Y_{1k}(a)A_k\rangle-r_k=0$.
\item The \emph{commutator} system: $z=(a,u,A_2,A_3)$ and the four entries of $[P_2(a),P_3(a)]=0$.
\item The \emph{paired} system for $\rho\in\Hom(L,\Qbar)$, with $\sigma=\rho|_K$: $z=(a,u,A_2,A_3,R,\allowbreak\rho(u),\rho(A_2),\rho(A_3))$ with $R=\rho(a)/a$, the paired equations of \cref{prop:equations}(c) with $\rho(A_k)$ for $\sigma(A_k)$, and the second base equations $\rho(u)_\nu-g^\sigma_\nu(aR)=0$.
\item The \emph{transported} system for an exceptional $(\sigma|_K,g)$, with isogenies $\varphi_{0i}$ and scalars $\mu_k$ as in \cref{prop:transported}: $z=(a,u,A_2,A_3,\widehat A_2,\widehat A_3)$ with $\widehat A_k=\mu_kA_k$, and \eqref{eq:transported}.
\end{enumerate}
The base equations hold at the places $v$ with $\tilde s\in\Delta_v$, and in (III) the second ones where also $\rho(\tilde s)\in\Delta^\sigma_v$, which is the case there by \cref{prop:equations}(c).

\section{Nonvanishing of the systems}\label{sec:nonidentity}

This section proves that the systems of \cref{sec:systems}, at the places where \cref{sec:proof} uses them, satisfy hypothesis~(iv) of \cref{thm:interpolation} (\cref{prop:nonidentity}), and that there are finitely many exceptional correspondences (\cref{prop:hecke}). The sign argument is \cref{lem:sign}.

\subsection{Monodromy}
We use three facts of linear algebra over $\C$. (L1) For $0\ne Z\in M_2$, $\gamma\mapsto\tr(\gamma Z)$ is not constant on $\SL_2$, since the $\gamma-1$ span $M_2$. (L2) For invertible $B,X$, the matrices $B\gamma X$, $\gamma\in\SL_2$, span $M_2$. (L3) The maps $Z\mapsto\gamma Z\gamma'^{-1}$, $(\gamma,\gamma')\in\SL_2^2$, span $\End(M_2)=M_2\otimes M_2^{\mathrm{op}}$.

\begin{lemma}\label{lem:monodromy}
Let $W^\circ$ be a smooth connected complex variety and $\tilde s\colon W^\circ\to\widetilde C^0$ a dominant morphism.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The identity component of the Zariski closure of the monodromy of $H_1(E_1)\oplus H_1(E_2)\oplus H_1(E_3)$ pulled back to $W^\circ$ is $\SL_2^3$.
\item Let $\sigma\in\Hom(K,\Qbar)$ and let $\tilde s'\colon W^\circ\to\widetilde C^{\sigma,0}$ also be dominant. Let $\mathfrak M$ be the identity component of the Zariski closure of the monodromy of the six local systems $H_1(E_i)$ and $H_1(E_i^\sigma)$ pulled back by $\tilde s$ and $\tilde s'$. Then $\mathrm{Lie}\,\mathfrak M$ is a sum of simple ideals, each mapping isomorphically onto the $\mathfrak{sl}_2$ of one of the six factors or onto those of two factors $E_i$, $E_j^\sigma$, one from each side. For each such pair there is $m\ge1$ with $\Phi_m(j_i(\tilde s(w)),j_j^\sigma(\tilde s'(w)))=0$ for all $w\in W^\circ$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Over a finite étale cover of $\widetilde C^0$ the families $E_i$ become isomorphic to the pullbacks of the Legendre family used by Habegger and Pila, since the $j$-invariants agree and avoid $0$ and $1728$. So for $\widetilde C^0$ in place of $W^\circ$ the assertion is \cite[(10)]{HP12}, which applies because the coordinates of $C$ are nonconstant and no two are related by a modular polynomial. A dominant morphism of irreducible normal varieties induces a homomorphism of fundamental groups with image of finite index, so passing to $W^\circ$ does not change the identity component.

(b) Let $\mathfrak g=\mathrm{Lie}\,\mathfrak M\subset\mathfrak{sl}_2^6$. By (a) on each side, $\mathfrak g$ maps onto each factor, so its radical maps to solvable ideals of $\mathfrak{sl}_2$, which are $0$, and $\mathfrak g$ is semisimple. Each simple ideal maps isomorphically onto the factors it does not kill, and each factor receives exactly one simple ideal. By (a), no ideal reaches two factors of the same side. If an ideal maps onto the factors of $E_i$ and $E_j^\sigma$, the isomorphism between them is defined over $\Q$ and inner, $\mathrm{Ad}(h)$ with $h\in\Hom(H_1E_i,H_1E_j^\sigma)\otimes\Q$, since $\mathfrak{sl}_2$ has no outer automorphisms and $\mathrm{PGL}_2(\Q)$ lifts to $\GL_2(\Q)$. Over a finite étale cover $W''$ of $W^\circ$ on which the monodromy lies in $\mathfrak M$, $h$ is then a flat section, and the flat sections of $\Hom(H_1E_i,H_1E_j^\sigma)\otimes\Q$ form the line $\Q h$, the invariants of the graph of $\mathrm{Ad}(h)$ in $\mathrm{std}\otimes\mathrm{std}$. By the theorem of the fixed part \cite[Cor.~4.1.2]{Del71}, applied to $H^2$ of $E_i\times_{W''}E_j^\sigma$, this line is a sub-Hodge structure; being of dimension one in $H^1\otimes H^1$, it is of type $(1,1)$, so $h$ is of type $(0,0)$ in $\Hom(H_1,H_1)$ at every point. A Hodge class there is a rational multiple of an isogeny. The primitive integral multiple of $h$ has elementary divisors $(1,m)$, so it is an isogeny with cyclic kernel, of constant degree $m$.
\end{proof}

\subsection{Finiteness of the exceptional correspondences}

\begin{proposition}\label{prop:hecke}
There are only finitely many exceptional correspondences.
\end{proposition}

\begin{proof}
We deduce this from \cite[Thm.~7.1]{PT16}; \cite[Prop.~3.4]{OpenAIA2} gives a direct argument in $\mathcal A_2$. Fix $\sigma$; there are finitely many. The surface $C\times C^\sigma\subset Y(1)^6$ lies in no proper special subvariety. For $g=(m_1,m_2,m_3)$, $T_g$ is special and irreducible, since each $\Phi_m$ is irreducible, and does not contain $C\times C^\sigma$. So a curve $Z\subset T_g\cap(C\times C^\sigma)$ dominating $C$ and $C^\sigma$ is a component of this intersection. It is atypical, as $1>2+3-6$, strongly atypical, as the coordinates of $C$ and $C^\sigma$ are nonconstant, and maximal, since a larger strongly atypical subvariety would be $C\times C^\sigma$ itself, which is not atypical. By that theorem for $C\times C^\sigma$ there are finitely many such $Z$. Each lies in $T_g$ for one $g$ only, since for $m\ne m'$ the irreducible polynomials $\Phi_m$ and $\Phi_{m'}$ have finitely many common zeros and $y_i$ is nonconstant on $Z$.
\end{proof}

\subsection{Continuation}

\begin{lemma}[{cf.\ \cite[Lemma~7.1]{OpenAIA2}}]\label{lem:continuation}
Let one of the systems of \cref{sec:systems} be given, with its point $z$. Let $W\ni z$ be an irreducible closed subvariety of the affine space of $z$ on which $a$ is nonconstant, and $D$ a prime divisor of the normalization of $W$ above a component of $W\cap\{a=0\}$. Suppose that every equation of the system vanishes identically on the branch of $W$ at a general point of $D$. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item the coordinates $u$ define a nonconstant morphism $\tilde s\colon W\to\widetilde C$ with $\theta\circ\tilde s=a$, and for the paired system the coordinates $\rho(u)$ define a nonconstant $\tilde s'\colon W\to\widetilde C^\sigma$ with $\theta^\sigma\circ\tilde s'=aR$;
\item on a smooth connected dense open $W^\circ\subset W$ all equations continue analytically along paths, and continuation along a loop $\gamma$ at $w\in W^\circ$ replaces each transport $T_i$ by $T_i\eta_i(\gamma)$, where $\eta_i(\gamma)$ is parallel transport around the reversed loop $\gamma^{-1}$ on the fiber at $\tilde s(w)$, and leaves the coordinates unchanged;
\item the matrices $A_2,A_3$ and, for the paired and transported systems, $\rho(A_k)$ and $\widehat A_k$, are invertible at a general point of $W^\circ$.
\end{enumerate}
\end{lemma}

\begin{proof}
On the branch, $u=g(a)$, so the branch is mapped into $\widetilde C^0$ with $\theta(u)=a$. The branch is Zariski dense in $W$, so the equations of $\widetilde C^0$ in $\A^m$ and $\theta(u)-a$ vanish on $W$; this gives $\tilde s$, which is nonconstant because $a$ is. The same argument gives $\tilde s'$ in the paired case. If $\tilde s'$ were constant, $aR=\theta^\sigma(\tilde s')$ would be a constant that tends to $0$ on the branch, so $aR$ and then $R$ would vanish on $W$, whereas $R(z)=\rho(a)/a\ne0$. Let $W^\circ\subset W$ be a smooth connected dense open on which $\tilde s$ and $\tilde s'$ land in $\widetilde C^0$ and $\widetilde C^{\sigma,0}$. On the branch, $T_i(a)$ is the transport from $\tilde s(w)$ to $\tilde s_0$, a horizontal section of the pulled-back Gauss--Manin connection; it continues along paths in $W^\circ$ as such, and around a loop it is multiplied on the right by the monodromy. The equations are polynomial in the coordinates and the transports, so they continue as identities. For (iii), the determinants are regular functions on $W$ that do not vanish at $z$.
\end{proof}

\subsection{The signs}
For a transported system put $\varepsilon_k=(m_k/m_1)\mu_{0k}\mu_k\in\{\pm1\}$, $k=2,3$.

\begin{lemma}[{cf.\ \cite[Prop.~7.4]{OpenAIA2}}]\label{lem:plus}
If \eqref{eq:transported} for one $k$ and the base equations vanish identically on a branch as in \cref{lem:continuation}, then $\varepsilon_k=+1$.
\end{lemma}

\begin{proof}
Fix a general $w\in W^\circ$, put $X=A_k(w)$, $\widehat X=\widehat A_k(w)$, and let $Y(v)=T_kvT_1^{-1}$ with the continued transports at $w$. By \cref{lem:continuation} and \cref{lem:monodromy}(a),
\[
\langle f_{0k},Y(\gamma X\gamma'^{-1})\rangle=\frac{m_k}{m_1}\,\langle C_k,Y(\gamma\widehat X\gamma'^{-1})\rangle\qquad\text{for all }(\gamma',\gamma)\in\SL_2^2,
\]
and by (L3) with $\gamma(\cdot)\gamma'^{-1}$ replaced by any linear map $\Phi$ of $M_2$. Put $\lambda_b(v)=\langle b,Yv\rangle$; $b\mapsto\lambda_b$ is injective, since the pairing is non-degenerate and $Y$ is invertible. The identity says $\lambda_{f_{0k}}\otimes X=(m_k/m_1)\,\lambda_{C_k}\otimes\widehat X$ in $M_2^*\otimes M_2$. Both sides are nonzero, so $\lambda_{f_{0k}}=t\lambda_{C_k}$ and $tX=(m_k/m_1)\widehat X$ for a scalar $t$. The first relation says $f_{0k}=tC_k=t\mu_{0k}f_{0k}$, so $t=1/\mu_{0k}$. The second says $\widehat A_k=(m_1t/m_k)A_k$ at a general point of $W$, hence on $W$ and at $z$, where $\widehat A_k=\mu_kA_k$. So $\mu_k=m_1/(m_k\mu_{0k})$ and $\varepsilon_k=1$.
\end{proof}

At the point, \eqref{eq:transported} is an identity when $\varepsilon_k=+1$ and says $\trd(w_k)=0$ when $\varepsilon_k=-1$.

\begin{lemma}[{cf.\ \cite[Lemma~7.3]{OpenAIA2}}]\label{lem:sign}
Let $\mathfrak P$ be a non-commuting place over $p\notin S$ as in \cref{prop:transported}, with $\sigma\in D_{\mathfrak P}$ inducing the $p$-th power map on the residue field. Let $F_i\colon\overline E_i\to\overline E_i^{(p)}$ be the relative Frobenius, where $\overline E_i^{(p)}$ is the reduction of $E^\sigma_{i,\sigma(s)}$, and $\psi_i=\bar\varphi_i^{-1}F_i\in\End(\overline E_i\otimes\overline k)\otimes\Q$. Then $\nrd\psi_i=p/m_i$ and $\psi_1w_k\psi_1^{-1}=\varepsilon_kw_k$ for $k=2,3$. In particular $\varepsilon_2=\varepsilon_3=+1$ is impossible.
\end{lemma}

\begin{proof}
Since $\sigma$ induces the Frobenius, the reduction of $f_k^\sigma$ is $\bar f_k^{(p)}=F_k\bar f_kF_1^{-1}$, by naturality of the relative Frobenius, and likewise for $f_{0k}^\sigma$. With $\bar\varphi_{0i}=\bar\varphi_i$, the reductions of $\hat f_k$ and $C_k$ are $\psi_k\bar f_k\psi_1^{-1}=\mu_k\bar f_k$ and $\psi_k\bar f_{0k}\psi_1^{-1}=\mu_{0k}\bar f_{0k}$. Dualizing the second, with $\psi^\vee=\nrd(\psi)\psi^{-1}$, gives $\psi_1\bar f_{0k}^\vee\psi_k^{-1}=\mu_{0k}(m_k/m_1)\bar f_{0k}^\vee$, and multiplying, $\psi_1w_k\psi_1^{-1}=\varepsilon_kw_k$. If both signs are $+1$, $\psi_1$ commutes with $w_2$ and $w_3$, which generate $B$ at a non-commuting place, so $\psi_1\in\Q$ and $\nrd\psi_1=\psi_1^2=p/m_1$ is a square in $\Q$, which is impossible as $p\nmid m_1$.
\end{proof}

\begin{remark}\label{rem:diagonal}
For $\sigma=\mathrm{id}$ and $g=(1,1,1)$, $T_g$ is the diagonal, which contains the diagonal of $C\times C$, so $(\mathrm{id},(1,1,1))$ is always exceptional. Now let $\sigma\in D_{\mathfrak P}$ be as in \cref{prop:equations}(c) and suppose that it induces the $p$-power Frobenius on the residue field. The paired equations can be identities: if $\sigma|_L=\mathrm{id}$, then $R=1$ and both sides coincide. Such places are commuting. Indeed the residue field of $L$ at $\mathfrak P$ is then $\mathbb F_p$, so $\overline E_1$ and $w_2,w_3$ are defined over $\mathbb F_p$ and commute with the Frobenius endomorphism $\pi$ of $\overline E_1$. If $\overline E_1$ is supersingular, $\pi^2=-p$ as $p\ge5$, so $\pi\notin\Q$; if $w_2,w_3$ did not commute, $\pi$ would be central in $B$, hence in $\Q$.
\end{remark}

\subsection{Nonvanishing}

\begin{proposition}\label{prop:nonidentity}
Let $s$ be a modular point and one of the systems of \cref{sec:systems} be given, with its point $z$: a fixed system, the commutator system, a paired system with $(s,\rho(s))$ on no $T_g$ with $(\rho|_K,g)$ exceptional, or a transported system with the data of \cref{prop:transported} at a non-commuting place and a lift of the $p$-power Frobenius as in \cref{lem:sign}. Then for every $W$ and $D$ as in \cref{lem:continuation}, some equation of the system is not identically zero on the branch of $W$ at a general point of $D$.
\end{proposition}

\begin{proof}
Suppose all equations vanish identically there. If $\tilde s$ is as in \cref{lem:continuation}, it is dominant, and by \cref{lem:monodromy}(a) the continued identities hold with $(\eta_1,\eta_2,\eta_3)$ ranging over $\SL_2^3$. Fix a general $w\in W^\circ$, let $X_k=A_k(w)$, invertible, and let $T_i$ be the continued transports at $w$.

\emph{Fixed system.} The first equation becomes $\tr(f_{02}^\vee T_2\eta_2X_2\eta_1^{-1}T_1^{-1})=r_2$. With $\eta_1=1$ the left side is $\tr(\eta_2Z)$ with $Z=X_2T_1^{-1}f_{02}^\vee T_2\ne0$, which is not constant by (L1).

\emph{Commutator system.} Conjugating by $T_1\eta_1$ and taking $\eta_1=1$, the equations become $[B_2\eta_2X_2,B_3\eta_3X_3]=0$ for all $\eta_2,\eta_3$, with $B_k=N_{0k}^{-1}T_1^{-1}f_{0k}^\vee T_k$ invertible. By (L2) the $B_2\eta_2X_2$ span $M_2$, so every $B_3\eta_3X_3$ is scalar; but these span $M_2$ too.

\emph{Paired system.} By \cref{lem:continuation}, $\tilde s'$ is nonconstant, hence dominant; let $\mathfrak M$ be as in \cref{lem:monodromy}(b). The first paired equation continues to $\tr(f_{02}^\vee T_2\eta_2X_2\eta_1^{-1}T_1^{-1})=\tr((f_{02}^\sigma)^\vee T_2'\eta_2'X_2'\eta_1'^{-1}T_1'^{-1})$ on $\mathfrak M$, where primes refer to $C^\sigma$ and $X_2'=\rho(A_2)(w)$. If the simple ideal at the factor $E_2$ reaches neither $E_1^\sigma$ nor $E_2^\sigma$, the corresponding subgroup of $\mathfrak M$ acts through $\SL_2$ on $H_1E_2$ and trivially on $H_1E_1$, $H_1E_1^\sigma$, $H_1E_2^\sigma$, and by (L1) it changes the left side and not the right. So $E_2$, and likewise $E_1$, is paired with $E_1^\sigma$ or $E_2^\sigma$, and symmetrically. The second paired equation gives the same for $\{E_1,E_3\}$ and $\{E_1^\sigma,E_3^\sigma\}$. As $E_1$ has one partner, it is $E_1^\sigma$, and then $E_2$ and $E_3$ are paired with $E_2^\sigma$ and $E_3^\sigma$. By \cref{lem:monodromy}(b) there is $g=(m_1,m_2,m_3)$ with $\Phi_{m_i}(j_i(\tilde s),j_i^\sigma(\tilde s'))=0$ on $W^\circ$. The closure of the image of $W$ in $C\times C^\sigma$ is irreducible, contained in $T_g\cap(C\times C^\sigma)$, which is a proper closed subset of the surface, and has nonconstant projections. So it is a curve dominating both factors, $(\sigma,g)$ is exceptional, and the image $(s,\rho(s))$ of $z$ lies in $T_g$, contrary to the hypothesis.

\emph{Transported system.} By \cref{lem:plus}, $\varepsilon_2=\varepsilon_3=+1$, which \cref{lem:sign} excludes.
\end{proof}

\section{Proof of \texorpdfstring{\cref{thm:height}}{Theorem 1.3}}\label{sec:proof}

\subsection{The interpolation theorem}
For a tuple $x=(x_1,\dots,x_r)$ over a number field $F$ let $h_{\mathrm{aff}}(x)=\sum_vn_v\log\max(1,|x_1|_v,\dots,|x_r|_v)$, and for a polynomial let $h_{\mathrm{aff}}$ be that of its coefficients. A weighted collection of places of $F$ may split a place into places of a larger field, with weights $n_v$ that add up to the weight of the place they split. We use the following theorem of OpenAI's preprint, in our notation.

\needspace{6\baselineskip}
\begin{theorem}[{\cite[Thm.~2.1]{OpenAIA2}}]\label{thm:interpolation}
Fix integers $N,\chi_1,b\ge1$, a real number $C_0\ge2$, and a finite list of regular algebraic germs and of horizontal matrix germs, in rational frames, of connections regular at their centers, on fixed algebraic curves over number fields, with their duals and inverses. There is $C_1$, depending only on these data, with the following property. Let $d,h\ge2$, let $z=(a,U)\in\A^N(\Qbar)$ with $a\ne0$, let $V$ be a weighted collection of places of a number field $F$ containing the coordinates of $z$, and let
\[
E_\alpha(a,U)=\sum_{j\ge0}a^je_{\alpha,j}(U)\qquad(1\le\alpha\le\chi\le\chi_1)
\]
be such that each equation $E_\alpha(a,U)=0$ holds in $\C_v$ for every $v\in V$, and:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $h_{\mathrm{aff}}(z)\le C_0d^{C_0}h$, $|a|_v<1$ for $v\in V$, $\sum_{v\in V}n_v\log|a|_v^{-1}\ge h/(C_0d^{C_0})$ and $\sum_{v\in V}n_v\log^+\|U\|_v\le C_0d^{C_0}(1+\log h)^{C_0}$, where $\log^+\|U\|_v=\log\max(\{1\}\cup\{|U_i|_v:1\le i<N\})$;
\item the $e_{\alpha,j}$ are polynomials over $F$ with $\deg e_{\alpha,j}\le C_0(1+j)$ and $h_{\mathrm{aff}}(e_{\alpha,j})\le C_0(1+j+d)^{C_0}(1+\log h)^{C_0}$, and there are $b_v\ge0$ with $\sum_{v\in V}n_vb_v\le C_0d^{C_0}(1+\log h)^{C_0}$ and
\[
\Bigl|\sum_{j\ge\ell}a^je_{\alpha,j}(U)\Bigr|_v\le|a|_v^\ell\exp((\ell+1)b_v)\qquad(\ell\ge0,\ v\in V);
\]
\item as analytic functions of $(a,U)$, the $E_\alpha$ are polynomial combinations of degree at most $b$ of the coordinates and the fixed germs evaluated at $a$, and possibly at $aR$ for a coordinate $R$ of $U$, with constant coefficients that may depend on $z$;
\item for every irreducible closed $W\subset\A^N_{\Qbar}$ containing $z$ on which $a$ is nonconstant, and every prime divisor $D$ of the normalization of $W$ above a component of $W\cap\{a=0\}$, some $E_\alpha$ is not identically zero on the branch of $W$ at a general point of $D$.
\end{enumerate}
Then $h\le C_1d^{C_1}$.
\end{theorem}

\subsection{Heights}
Let $\overline C$ be the smooth projective curve containing $\widetilde C$ and $h_{[\tilde s_0]}$ a Weil height for the divisor $[\tilde s_0]$. In what follows we leave out the finitely many modular points at a singular point of $C$ and those whose points over them lie outside $\widetilde C^0$ or have $a=0$. For a remaining modular point $s$ let $h=h(s)+c_0$, where $c_0$ is a suitable constant, and $d=\max(2,[K(s):K])$, and let $L=K(s)(f_2,f_3)$, so that $[L:\Q]\le4[K:\Q]d$ and, by Gaudron and R\'emond's estimate with Silverman's comparison as in \cref{sec:deduction}, $M_2,M_3\le c(dh)^c$.

\begin{lemma}\label{lem:heights}
\textup{(a)} For each rational function $y$ on $\overline C$ there is $c_y$ such that $h(y(\tilde s))\le c_yh$ whenever $y$ is regular at $\tilde s$. \textup{(b)} $h_{[\tilde s_0]}(\tilde s)\ge h/c-c$.
\end{lemma}

\begin{proof}
For an effective divisor $D'$ of degree $n$ on $\overline C$, $(n+1)[\tilde s_0]-D'$ has positive degree, hence is ample, so $h_{D'}\le(n+1)h_{[\tilde s_0]}+c$. With $D'=j_i^*(\infty)$ this gives $h(x_i)\le c\,h_{[\tilde s_0]}(\tilde s)+c$, which is (b). Conversely $2j_1^*(\infty)-[\tilde s_0]$ has positive degree, so $h_{[\tilde s_0]}\le2h(x_1)+c$, and $h(y(\tilde s))=h_{y^*(\infty)}(\tilde s)+O(1)\le(\deg y+1)h_{[\tilde s_0]}(\tilde s)+c$.
\end{proof}

For \cref{lem:mass} we follow the proof of \cite[Lemma~6.1]{OpenAIA2}; its error term $c(1+\log dh)^2$ becomes $c(1+\log dh)$ here, by Mertens's theorem in (a). Let $P(a)$ be the set of primes $p\notin S$ below a place $v$ of $L$ with $|a|_v<1$.

\begin{lemma}\label{lem:mass}
\textup{(a)} $\sum_{p\in P(a)}\beta_p\le c(1+\log dh)$.
\textup{(b)} Let $V_0$ be the set of places $v$ of $L$ with $\tilde s\in\Delta_v$ that are archimedean, or lie over $p\in S$ with $E_{b_1}$ potentially good at $v$, or lie over $p\notin S$ with $|a|_v<e^{-2\beta_p}$. Outside a finite set of $s$,
\[
\sum_{v\in V_0}n_v\log|a|_v^{-1}\ge h/c-c(1+\log dh).
\]
\end{lemma}

\begin{proof}
(a) If $|a|_v<1$ at $v\mid p$, then $n_v\log|a|_v^{-1}\ge n_v\log p/e_v\ge\log p/[L:\Q]$. So $\sum_{p\in P(a)}\log p\le X:=\max\{2,[L:\Q]h(a)\}$, and $X\le cdh$ by \cref{lem:heights}(a). The primes of $P(a)$ above $X$ are at most $X/\log X$ in number, each with $\beta_p\le2\log X/X$, and $\sum_{p\le X}\beta_p\le2\log X+c$ by Mertens's theorem.

(b) Choose local Weil functions $\lambda_v$ for $[\tilde s_0]$ from the section $\tilde s_0$ on the integral model at every $v$ over $p\notin S$, so that $\sum_vn_v\lambda_v(\tilde s)=h_{[\tilde s_0]}(\tilde s)+O(1)\ge h/c-c$. For $v$ over $p\notin S$ the model is smooth near $\tilde s_0$ with $\theta$ a local equation of the section $\tilde s_0$, so $\lambda_v(\tilde s)=\log|a|_v^{-1}$ on the residue disk and $\lambda_v(\tilde s)=0$ off it. For $v$ archimedean or over $S$, $\lambda_v=\log|\theta|_v^{-1}+O(1)$ on $\Delta_v$ and $\lambda_v\le c$ off it, uniformly in the field. At the places over a place $w_0$ as in \cref{lem:tate}, $\tilde s\notin\Delta_v$ outside a finite set. The places over $p\notin S$ with $e^{-2\beta_p}\le|a|_v<1$ contribute at most $2\beta_p$ for each $p\in P(a)$, which (a) bounds.
\end{proof}

\subsection{The groups}
For each place $\mathfrak P$ of a Galois closure $\widetilde L$ of $L$ over $\Q$, above $p\notin S$, fix $\sigma_{\mathfrak P}\in D_{\mathfrak P}$ inducing the $p$-th power map on the residue field. We split each place of $V_0$ over $p\notin S$ that is not commuting into the places of $\widetilde L$ above it.

\begin{proposition}[{cf.\ \cite[Prop.~6.5]{OpenAIA2}}]\label{prop:groups}
The places of $V_0$, split in this way, fall into at most $cd$ groups. To each group belongs one of the systems of \cref{sec:systems}, with its point $z$, such that every equation of the system holds in $\C_v$ at every place $v$ of the group, and such that the hypotheses of \cref{prop:nonidentity} hold:
\begin{enumerate}[label=\textup{(\Roman*)}]
\item at the places that are archimedean or over $S$, the fixed system with the constants of \cref{prop:equations}(a), one group for each pair $(r_2,r_3)$;
\item at the commuting places, the commutator system;
\item at a non-commuting $\mathfrak P$ with $(s,\sigma_{\mathfrak P}(s))$ on no $T_g$ with $(\sigma_{\mathfrak P}|_K,g)$ exceptional, the paired system with $\rho=\sigma_{\mathfrak P}|_L$;
\item at the other non-commuting $\mathfrak P$, the transported system of \cref{prop:transported}.
\end{enumerate}
\end{proposition}

\begin{proof}
The equations hold by \cref{prop:equations,prop:transported}, since $|a|_v<e^{-2\beta_p}$ at the places over $p\notin S$. The point of a paired system depends on $\mathfrak P$ only through $\rho$, and so does the condition in (III), since $\sigma_{\mathfrak P}(s)=\rho(s)$. The data $(\sigma_{\mathfrak P}|_K,g,(\varphi_{0i}),(\mu_k))$ of the systems in (IV) lie in a finite set, by \cref{prop:hecke} and since the $\varphi_{0i}$ and $\mu_k$ do. The places of $L$ over $\infty$ and over each prime of $S$ are at most $[L:\Q]$ in number, and $\rho$ ranges over the $[L:\Q]$ embeddings of $L$, so there are at most $(2+|S|)[L:\Q]+c\le c'd$ groups.
\end{proof}

\subsection{Sizes}

\begin{lemma}[{cf.\ \cite[Prop.~6.5]{OpenAIA2}}]\label{lem:sizes}
Let $z=(a,U)$ be the point of a group of \cref{prop:groups} and $V$ its places. In these estimates put $r_2=r_3=0$ outside system~\textup{(I)}. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $h_{\mathrm{aff}}(z)\le c(h+\log d)$;
\item $\log^+\|U\|_v=0$ for $v$ over $p\notin S$, $\log^+\|U\|_v\le\frac12\log\max(M_2,M_3)+c$ for $v$ archimedean, and $\log^+\|U\|_v\le c$ for $v$ over $S$; so $\sum_{v\in V}n_v\log^+\|U\|_v\le c(1+\log dh)$;
\item $\deg e_{\alpha,j}\le2(1+j)$ and $h_{\mathrm{aff}}(e_{\alpha,j})\le c(1+j)^2+\log\max(1,|r_2|,|r_3|)\le c(1+j+d)^2(1+\log h)$;
\item the tail bound of \cref{thm:interpolation}(ii) holds with $b_v=\beta_p$ for $v$ over $p\notin S$ and $b_v=c+2\log^+\|U\|_v+\log\max(1,|r_2|_v,|r_3|_v)$ at the other places, and $\sum_{v\in V}n_vb_v\le c(1+\log dh)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{lem:frames}, $h_{\mathrm{aff}}(A_k)\le\frac12\log M_k+c(1+h)$, which is at most $c(h+\log d)$. By \cref{lem:heights}(a), $h(a),h(u_\nu)\le ch$. Conjugation preserves heights, $h(R)\le2h(a)$, and $\widehat A_k=\mu_kA_k$ with $\mu_k$ in a finite set.

(b) At $v$ over $p\notin S$ with $\tilde s\in\Delta_v$, $j_i(\tilde s)\equiv b_i$ with $b_i$ and $b_i-1728$ units, so the model of $E_{i,s}$ in \cref{sec:fixed} has integral coefficients and unit discriminant, and $\|A_k\|_v\le1$ by \cref{lem:integral}(a). Since $\sigma_{\mathfrak P}$ preserves $|\cdot|_{\mathfrak P}$, $\|\rho(A_k)\|_{\mathfrak P}=\|A_k\|_{\mathfrak P}$; also $|R|_{\mathfrak P}=1$ in~\textup{(III)}, while $|\mu_k|_v=1$ in~\textup{(IV)} as $p\nmid m_1m_k$, $u$ is integral on the residue disk, and $|a|_v<1$. At an archimedean $v$, $j_i(\tilde s)$ stays in a compact subset of $\C\smallsetminus\{0,1728\}$, so \cref{lem:archimedean} gives the bound for $A_k$, and $a$, $u$ are bounded on $\Delta_v$. At $v$ over $S$, a fixed change of coordinates takes the model to one of good reduction on $\Delta_v$, and \cref{lem:integral}(a) gives $\|A_k\|_v\le c$. The archimedean weights add up to $1$ and those over $S$ to at most $|S|$; and $\max(M_2,M_3)\le c(dh)^c$.

(c) Each fixed germ $Z(a)=\sum_nZ_na^n$ has $\|Z_n\|_v\le|n!|_v^{-1}$ at the places over $p\notin S$, by the proof of \cref{lem:comparison}, and $\|Z_n\|_v\le c\varrho^{-n}$ at the finitely many others, with $\varrho$ as in \cref{sec:fixed}. So $h_{\mathrm{aff}}(Z_n)\le\log n!+c(1+n)$. The coefficient of $a^j$ in an equation is a sum of at most $c(1+j)^5$ products of at most six such coefficients with indices adding up to $j$, of the fixed constants, of powers of $R$ where it occurs, and of the coordinates, which occur with degree at most $2$, and in the paired equations at most $j+1$. The constants $r_k$ are integers with $|r_k|\le c\sqrt{N_{0k}M_k}\le c(dh)^c$.

(d) At $v$ over $p\notin S$, all coordinates and fixed constants have absolute value at most $1$, and in system~\textup{(III)} the factor $R$ satisfies $|R|_v=1$, so $|e_{\alpha,j}(U)|_v\le e^{j\beta_p}$, and since $|a|_ve^{\beta_p}<1$,
\[
\Bigl|\sum_{j\ge\ell}a^je_{\alpha,j}(U)\Bigr|_v\le\sup_{j\ge\ell}(|a|_ve^{\beta_p})^j\le|a|_v^\ell e^{\ell\beta_p}.
\]
At the other places $|a|_v\le r_v$, with $r_v<1$ and $r_v<\varrho/2$ by \cref{sec:fixed}, and the geometric series gives the bound with the stated $b_v$. The sum over $v$ is at most $\sum_{p\in P(a)}\beta_p+c+2\sum_vn_v\log^+\|U\|_v+\log\max(1,|r_2|,|r_3|)$, which (b), (c) and \cref{lem:mass}(a) bound.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:height}}{Theorem 1.3}}
We also leave out the finite sets of \cref{lem:tate,lem:mass}; the heights of the points left out are bounded. Let $s$ be another modular point. By \cref{lem:mass}(b), either $h\le cd^c$, or the places of $V_0$ carry $\sum_{V_0}n_v\log|a|_v^{-1}\ge h/c$, and then, by \cref{prop:groups}, one group $V$ carries at least $h/(cd)$. We apply \cref{thm:interpolation} to this group, with $F=L$ for systems~\textup{(I)} and~\textup{(II)} and $F=\widetilde L$ otherwise, its system and its point. The fixed germs are $T_i^{\pm1}$, $g_\nu$ and their conjugates by $\Hom(K,\Qbar)$, the dimension $N$, the number of equations and the degree $b\le6$ of the combinations are bounded, and the paired systems evaluate germs at $aR$, where $R$ is a coordinate of $z$. Hypotheses (i) and (ii) hold by \cref{lem:sizes} for a suitable fixed $C_0$, (iii) by construction, and (iv) by \cref{prop:nonidentity}. So $h\le C_1d^{C_1}$, and \cref{thm:height} follows. \qed

\appendix

\section{Frame estimates}\label{sec:frames}

This appendix bounds the matrices of isogenies in the frames of \cref{sec:fixed}, which gives the size estimates of \cref{lem:sizes}.

For a Weierstrass model $Y^2+a_1XY+a_3Y=X^3+a_2X^2+a_4X+a_6$ of an elliptic curve put $\omega=dX/(2Y+a_1X+a_3)$ and $\xi=X\omega$. For an isogeny $f\colon E\to E'$ we write $[f^*]$ for the matrix of $f^*$ on $H^1_{\mathrm{dR}}$ in such frames; the matrix of $f_*$ on $H_1^{\mathrm{dR}}$ in the dual frames is its transpose. A change of coordinates $X=u^2X'+r$, $Y=u^3Y'+su^2X'+t$ gives $\omega=u^{-1}\omega'$ and $\xi=u\xi'+(r/u)\omega'$, a change of frame of determinant $1$ whose entries have absolute values at most $e^{\ell}$, $\ell=\log\max(1,|u|,|u|^{-1},|r/u|)$.

\begin{lemma}\label{lem:integral}
Let $F$ be a finite extension of $\Q_p$ and $f\colon E_1\to E_2$ an isogeny of elliptic curves over $F$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $E_1,E_2$ have good reduction, then $[f^*]$ in the frames of models with integral coefficients and unit discriminant has entries in $\mathcal O_F$.
\item If $E_i$ is Tate's curve $\mathbb G_m/q_i^{\Z}$ with the model of \cite[(13)]{Tate95}, and $f$ lifts to $t\mapsto t^{\pm n}$ with $q_1^n=q_2^k$, then
\[
f^*\omega_2=\pm n\,\omega_1,\qquad f^*\xi_2=\pm\bigl((n\,s(q_2)-k\,s(q_1))\,\omega_1+k\,\xi_1\bigr),\qquad s(q)=-2\sum_{m\ge1}\frac{q^m}{(1-q^m)^2},
\]
and these entries lie in $\mathcal O_F$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\mathcal E$ be an elliptic curve over $\mathcal O_F$ with zero section $O$. Then $H^1_{\mathrm{dR}}(\mathcal E/\mathcal O_F)\cong H^0(\mathcal E,\Omega^1_{\mathcal E}(2O))$ \cite[(A1.2.3), p.~164]{Kat73}. With the Weierstrass parameter $T=-X/Y$ at $O$, $X=T^{-2}+\cdots$ and $\omega=(1+\cdots)dT$ with integral coefficients, so $\xi$ has leading term $T^{-2}dT$. For $\eta\in H^0(\mathcal E,\Omega^1(2O))$ with $T^{-2}$-coefficient $\mu$, $\eta-\mu\xi$ has at most a simple pole, hence none by the residue theorem, and lies in $H^0(\mathcal E,\Omega^1)=\mathcal O_F\omega$. So $(\omega,\xi)$ is a basis over $\mathcal O_F$, also for $p=2,3$. The models are Néron models of their generic fibers, so $f$ extends to them \cite[\S1.2, Prop.~8]{BLR90}, and $f^*$ preserves the lattices $H^1_{\mathrm{dR}}(\mathcal E_i/\mathcal O_F)$.

(b) In Tate's parametrization $\omega=dt/t$ \cite[(9)]{Tate95}, and $X=\mathcal X_q(t)+s(q)$ with $\mathcal X_q(t)=\sum_{m\in\Z}q^mt/(1-q^mt)^2$ \cite[(1)]{Tate95}. The case of $t\mapsto t^{-n}$ follows from that of $t^n$ by composing with $-1$, which acts by $-1$ on $H^1_{\mathrm{dR}}$. Clearly $(t^n)^*(dt/t)=n\,dt/t$. Put
\[
G_q(t)=\sum_{m\ge0}\frac{q^mt}{1-q^mt}+\sum_{m<0}\frac1{1-q^mt};
\]
then $dG_q=\mathcal X_q(t)\,dt/t$ and $G_q(qt)=G_q(t)+1$. So $(t^n)^*(\mathcal X_{q_2}dt/t)=d(G_{q_2}(t^n))$, and since $(q_1t)^n=q_2^kt^n$, the function $G_{q_2}(t^n)-kG_{q_1}(t)$ is invariant under $t\mapsto q_1t$. Such $q_1$-periodic rigid meromorphic functions on $\mathbb G_{m,F}^{\mathrm{an}}$ are rational functions on $E_1$ \cite{Tate95}, so $(t^n)^*(\mathcal X_{q_2}dt/t)\equiv k\,\mathcal X_{q_1}dt/t$ in $H^1_{\mathrm{dR}}(E_1)$, and adding $n\,s(q_2)\,dt/t$ gives the formula. As $|s(q)|\le|q|<1$ and $n,k\in\Z$, the entries are integral.
\end{proof}

\begin{lemma}\label{lem:archimedean}
Give $H^1_{\mathrm{dR}}$ of a complex elliptic curve the Hodge norm, for which $H^{1,0}\perp H^{0,1}$ and $\|\eta\|^2=|\int\eta\wedge\bar\eta|$ on each part, and $H_1^{\mathrm{dR}}$ the dual norm. An isogeny of degree $n$ multiplies these norms by $\sqrt n$. For the curve of \cref{sec:fixed} with invariant $j$, the frame $(\omega,\xi)$ and its dual frame have norms at most $\exp F_\infty(j)$, where
\[
F_\infty(j)\le c+\tfrac14\log^+|1/j|+\tfrac14\log^+|1/(j-1728)|+\tfrac12\log(1+\log^+|j|).
\]
So each entry of $[f^*]$ for an isogeny $f\colon E_{j_1}\to E_{j_2}$ of degree $n$ has absolute value at most $\sqrt n\exp(F_\infty(j_1)+F_\infty(j_2))$.
\end{lemma}

\begin{proof}
If $f$ is $z\mapsto\gamma z$ from $\C/\Lambda_1$ to $\C/\Lambda_2$ with $\gamma\Lambda_1\subset\Lambda_2$ of index $n$, then $|\gamma|^2\mathrm{covol}(\Lambda_1)=n\,\mathrm{covol}(\Lambda_2)$, and $f^*$ preserves the Hodge decomposition; this gives the first claim. Let $\tau$ be in the standard fundamental domain with $j(\tau)=j$ and $q=e^{2\pi i\tau}$. On $\C/(\Z+\tau\Z)$ the model of \cite[(A1.2.3), p.~160]{Kat73} has $c_4=E_4(\tau)$, $c_6=-E_6(\tau)$ and $\omega=2\pi i\,dz$, with $X=(2\pi i)^{-2}\wp(z)-1/12$. Our model has $c_4=j/(j-1728)$, $c_6=-j/(j-1728)$ and the same $b_2=1$, so the change between them has $u^2=E_4/E_6$ and $r=(u^2-1)/12$. From $E_4^3=j\Delta$, $E_6^2=(j-1728)\Delta$, the boundedness of $E_4,E_6$ on the fundamental domain and $|\Delta(\tau)|\ge c/(1+|j|)$ we get $\max(|u|,|u|^{-1},|r/u|)\le c(1+|1/j|+|1/(j-1728)|)^{1/4}$. Here $\|dz\|^2=\|d\bar z\|^2=2\,\mathrm{Im}\,\tau$, and by Legendre's relation $[\wp\,dz]=(-\eta_1+\pi/\mathrm{Im}\,\tau)\,dz-(\pi/\mathrm{Im}\,\tau)\,d\bar z$, where the quasi-period $\eta_1=(\pi^2/3)E_2(\tau)$ is bounded. So $2\pi i\,dz$ and $X\cdot2\pi i\,dz$ have norms at most $c(\mathrm{Im}\,\tau)^{1/2}$, and so does the dual frame, since the cup product of the two is a fixed nonzero constant. Finally $|j|\ge e^{2\pi\mathrm{Im}\,\tau}-c$, so $\mathrm{Im}\,\tau\le c(1+\log^+|j|)$.
\end{proof}

\begin{lemma}\label{lem:frames}
Let $s$ be a modular point with a point $\tilde s\in\widetilde C^0$ over it. Then $h_{\mathrm{aff}}(A_k)\le\frac12\log M_k+c(1+h)$ for $k=2,3$.
\end{lemma}

\begin{proof}
Let $F\supset L$ be a finite extension over which $E_{1,s}$ and $E_{k,s}$ have good or split multiplicative reduction at every finite place; the sums below do not change. At a finite place $v$ let $\ell_v(E)$ be the $\ell$ of the change from the model of \cref{sec:fixed} to a model with integral coefficients and unit discriminant, if $E$ has good reduction, or to Tate's model, if $E$ has split multiplicative reduction. By \cref{lem:integral}, $\log^+\|A_k\|_v\le\ell_v(E_{1,s})+\ell_v(E_{k,s})$. In the first case $u^{12}=\Delta/\Delta'$ with $\Delta=j^2/(j-1728)^3$ and $|\Delta'|_v=1$, and $r=(u^2b_2'-1)/12$ with $|b_2'|_v\le1$, so $\ell_v\le\log|12|_v^{-1}+\frac1{12}(2|\log|j|_v|+3|\log|j-1728|_v|)$. In the second case $|c_4|_v=|j/(j-1728)|_v=1=|E_4(q)|_v$, so $|u|_v=1$, $r=(u^2-1)/12$ and $\ell_v\le\log|12|_v^{-1}$. Since $\sum_vn_v|\log|y|_v|=2h(y)$ and $h(j-1728)\le h(j)+\log3456$, the finite places contribute at most $c(1+h(x_1)+h(x_k))$. At the archimedean places, \cref{lem:archimedean} and $\sum_{v\mid\infty}n_v\log^+|1/y|_v\le h(y)$ give at most $\frac12\log M_k+c(1+h)$, using $\sum_{v\mid\infty}n_v\log(1+\log^+|j|_v)\le\log(1+h(j))$ by concavity.
\end{proof}

\section*{Declarations}\phantomsection\label{sec:declarations}

\subsection*{Use of AI}
This paper and its results were produced by an AI research system that the author designed, built and directs, running on Anthropic's Claude Opus~5.5 in Claude Code and OpenAI's GPT-6.2 Astra in Codex. The author chooses the problems and prioritizes the work. Separate AI agents checked each result. The system also searched the literature and checked the citations against reliable sources. The author read the paper and takes full responsibility for all of the paper's contents.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}